\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\newtheorem{thm}{Theorem}

\author{Hsi-Che Zhou\\{\small Manuscript for independent review}}
\date{December 31, 2026}
\title{Finite approximation and degree bounds for the\\ lower peak of forest independence polynomials}
\begin{document}\maketitle
\begin{abstract}
Let $\mu(T)$ be the mean size of a uniformly random independent set of a finite tree $T$, and let $\alpha(T)$ be its independence number. Define $a_m=\min_{1\le |V(T)|\le m}\mu(T)/\alpha(T)$ and $a=\inf_m a_m$. We prove nonattainment of $a$ and the quantitative bounds
\[
 \frac{0.0136}{m}\le a_m-a\le\frac{9}{m}.
\]
The infimum is unchanged on trees with a bipartition $(A,B)$ satisfying $\deg_A\le37$ and $3\le\deg_B\le444$. The same limiting constant governs the lower normalized peak of forest independence polynomials. The proof combines terminal-star replication, recursive branch responses and entropy estimates. The exact value of $a$ remains open.
\end{abstract}
\section{The extremal parameter}
Write $\alpha$ for the independence number and $\mu$ for the uniform mean studied in \cite{A}. A peak here is a global mode of the independent-set size distribution. Write $a_m$ for the minimum of $\mu/\alpha$ on trees of orders $1$ through $m$, and $a=\inf_m a_m$.
\begin{thm}
For both forests and trees the lower limit as order tends to infinity of the minimum peak index divided by $\alpha$ equals $a$. For every positive integer $m$,
\[
 .0136/m\le a_m-a\le9/m.
\]
The infimum is unchanged on trees admitting a bipartition $(A,B)$ with degrees at most 37 on $A$ and between 3 and 444 on $B$.
\end{thm}
For the peak assertion we use the uniform linear variance bound and eventual unimodality of Fang et al.\ \cite{F}. By Chebyshev some index within $O(\sqrt n)$ of the mean has probability $\Omega(1/\sqrt n)$. Every intervening index up to any mode has at least this probability. Hence every mode is within $O(\sqrt n)$ of the mean and $\alpha\ge n/2$. The ratio for a forest is an $\alpha$-weighted average. Conversely join a new vertex to the roots of $r$ copies of a fixed rooted tree $(T,v)$. With $Z$ denoting the independence polynomial the new polynomial is
$Z_T^r+x Z_{T-v}^r$. The second term has exponentially small relative weight at one. The mean is $r\mu(T)+o(1)$ and the independence number is $r\alpha(T)+O(1)$. This proves the peak assertion.

\section{A finite witness and the record equations}
Write $R$ for joining a fresh root to the roots of its arguments and $R_k$ for the same operation on $k$ identical copies. Starting with $l=R()$ and $W=R(R(l,R(R(l,l))))$, apply $R_k$ successively for $k=3,8,5,7$. The resulting tree has order 6203, independence number 4236 and ratio below $.4733$. To reproduce the comparison, propagate the two independence numbers with root forbidden and forced. The former sums the child maxima and the latter adds one to the sum of the forbidden values. For the mean use the conditioning equations below, adding the root response to the sum of child means. The file \texttt{verify.py} checks all constants in rational arithmetic, using series bounds for logarithms.

For a fixed colouring define $X(U)=\mu(U)-c|A\cap V(U)|$. When choosing a record below, all proper subforests have nonnegative cost since their independence numbers dominate their counts of $A$ vertices.
\subsection{Record trees}\label{record-trees}

Take a new strict record of order \(n\) with ratio \(c=a_n<0.4733\). The
script provides a witness below this threshold. All smaller nonempty
forests have strictly larger ratio by additivity. Choose a maximum
independent set A and put B equal to its complement. If an edge has both
endpoints in B, cutting it yields two sides whose restricted A sets
remain maximum even after deleting the respective endpoint. Indeed any
improvement on one side would extend using the other side's A vertices.
Conditioning independent uniform samples on not containing both
endpoints can only lower each endpoint's occupancy, without changing the
conditional distributions given that endpoint status. The mean
contribution of each side is therefore between the means for the side
and the side minus the endpoint. Both exceed c times its unchanged
independence number, a contradiction. A B leaf could be swapped into A,
giving a forbidden edge for another maximum set unless the tree is a
single edge. Thus every B has degree at least two. These same arguments
apply to an earliest minimizer of any order cutoff except the singleton
case.

At any vertex v let \(S_v\) be the sum of X over components of \(T-v\).
Write \(x_i\) for their individual costs, \(t_i\) for their root absence
probabilities, \(d_i\) for their mean minus the mean after deleting
their root and \(z_i=x_i-d_i\). Put \(Q=\prod t_i\), \(p=Q/(1+Q)\).
Conditioning at v gives \[
0=S_v-c1_{v\in A}+p(1-\sum d_i).
\] At A vertices \(z_i\ge0\), so \(S_v\le c\). At B vertices
\(z_i\ge-c\) and \(S_v+Q(1+\sum z_i)=0\), forcing degree at least three.
In particular every edge component still has B degrees at least two.

\subsection{Small component gap}\label{small-component-gap}

Assume all forests through order N have ratio at least c, where
\(0<c\le0.4733\). Among bipartite trees with B degrees at least two and
\(4|U|+1\le N\), minimize X. For each such tree A is maximum by Hall's
condition (count the edges incident to any nonempty subset of B in a
forest). The minimum g is at least 0.0136. Here are details.

For a singleton the cost is at least .0267. Suppose for contradiction that the minimum is below .0136. Root the minimizing tree at an A
leaf and take a deepest B vertex. It has r leaf children and a nonempty
remaining component R on the parent side. R also has B degrees at least
two. Put \(\delta=1/2-c\), and let \(p\) be the occupancy of the chosen
B vertex. Conditioning at it gives \[
g=r\delta+X(R)+p(1-r/2-d_R),\qquad p\le1/(1+2^r).
\] Since \(d_R\le X(R)+c\) and \(X(R)\ge g\), the case \(r=1\) would
give \(g\ge(1+p)\delta+(1-p)g\), impossible for \(g<0.0136\). Assume
henceforth \(r\ge2\). For one leaf child let t be its absence
probability and d its deletion response. Set
\(J=r\delta+X(R)-g\ge r\delta\). Then \[
t=(1+p)/2,\qquad d=(1-p)(1/2+J)/(1+p).
\] Indeed removing the leaf doubles the B occupancy odds, lowers the
conditional mean when B is absent by 1/2, and leaves the conditional
mean when B is present unchanged.

Attach k copies at these marked leaves to a fresh B vertex for
\(k=3,4\). Nonnegative cost gives \(g\ge(d-1/k)t^k/(1+t^k)\). For
\(r\ge3\), \(d\ge(4/5)(1/2+3\delta)\) and \(t\ge1/2\), so \(k=3\) works.
For \(r=2\), \(1/2\le t\le3/5\) and \(d\ge b(1-t)/t\) with \(b=0.5534\).
Use \(k=4\). The polynomial \(bt^3-(b+1/4+0.0136)t^4\) is concave on
this interval and exceeds 0.0136 at both endpoints. This proves the gap.

At \(c=a\) this holds at all scales. Hence a is not attained, and
applying it to earliest minimizers proves the lower approximation bound.
At \(c=a_n\) at most three components of a vertex deletion can have
\(4|U|+1>n\). Consequently every degree is at most \(3+S_v/0.0136\),
giving the A bound 37.

\subsection{Entropy bound on the other
colour}\label{entropy-bound-on-the-other-colour}

For any B vertex define \(R=\sum_i(1-t_i)>0\). Remove component i,
retaining the vertex. Multiply the resulting nonnegative cost numerator
by \(t_i\) and subtract the original zero numerator. This gives \[
(1-t_i)S_v+t_ix_i\le-Q z_i\le Qc.
\] Thus \(x_i\le2Qc\) since \(t_i\ge1/2\). Summing gives \[
R S_v\le Q+\sum_i(1-t_i)x_i\le Q(1+2cR)\le1,
\] using \(Q\le e^{-R}\le1/(1+R)\).

Let \(L=\max_{v\in B}S_v\) and suppose \(L\ge6\). At every B vertex, \[
S_v\le(L+6/5)Q_v.
\] Indeed if \(Q_v\le1-1/L\), use \(R_v\ge1-Q_v\) and
\(S_v\le Q_v(1/R_v+2c)\). Otherwise use \(S_v\le L\) and
\(L/(1-1/L)\le L+6/5\).

Choose b attaining L. For each adjacent A vertex i, put \(w_i=1-t_i\).
Each further B child v of i has downward odds \(q_v\ge Q_v\) since the
upward factor is removed. Its downward response is at least \(-S_v\) by
nonnegative branch cost and additivity after root deletion. Since
\(0\le q_v\le1\), \(\log(1+q_v)\ge q_v\log2\). Therefore \[
d_i\le w_i\left(1+K\log((1-w_i)/w_i)\right),\qquad K=(L+6/5)/\log2.
\] This uses the exact product \(w_i/(1-w_i)=\prod_v(1+q_v)^{-1}\). Let
\(D=\deg(b)\le3+L/0.0136<75L\). Concavity of \(-w\log w\) and the
central equation now imply \[
1+2L+LR\le1+L/p=\sum d_i\le R(1+K\log(D/R)).
\] The function \(r(1-L+K\log(75L/r))\) increases up to \(1/L\) for
\(L\ge6\), by differentiation. Since \(R\le1/L\), \[
1+2L\le 1/L-1+(1+1.2/L)\log(75L^2)/\log2
\le -5/6+1.2\log(75L^2)/0.693.
\] At 6 the last expression is below 13, and thereafter its derivative
is below 2. Contradiction. Thus \(L<6\) and \(D\le444\).

\subsection{Finite scale}\label{finite-scale}

In a record tree larger than m, root arbitrarily and take a deepest
vertex with subtree order exceeding m. Its child components have
combined order at least m and each has order at most m. In each
component all B vertices have degree at least three except possibly one
with degree two. Edge counting gives \(3|B|-1\le |A|+|B|-1\), so at
least two thirds of the vertices lie in A. The sum of their costs is at
most \(S_v<6\) and at least \((a_m-c)2m/3\). Pass through the unbounded
strict records to obtain the stated upper bound. Their degrees give the
claimed reduction.

\section*{AI assistance and verification status}
The human contributor directed problem selection, research objectives, and methodological choices. ChatGPT was extensively used for mathematical exploration, proof development, computational checks, literature exploration, and manuscript drafting. The finite approximation bounds, nonattainment argument, degree reduction, and their supporting numerical comparisons have not been independently verified by a human expert. No claim of complete human understanding, independent human verification, or established priority is made.

\end{document}